\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newenvironment{proof}{\par\smallskip\noindent\textit{Proof.} }{\hfill$\square$\par\smallskip}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\ph}{\varphi}
\newcommand{\D}{\mathcal D}

\newcommand{\E}{\mathbb E}
\title{Prime cutoffs in translated sieve correlations over periods and intervals}
\author{Hugejile Liang}\date{}
\begin{document}
\maketitle
\begin{abstract}
For two fixed sieve patterns we compare a triangular sum of normalized correlations with its infinite Euler product limit. At a prime cutoff $cL$ for a window of length $L$, the infinite sum minus the truncated sum has leading term $L\Phi(c)/\log L$. We characterize the jumps of the second derivative of $\Phi$ and determine its small-ratio polynomial from overlap multiplicities and local obstructions. We give a uniform transfer estimate for long blocks of consecutive origins and a probabilistic estimate for a starting point uniform over a full period. For twin centres on a specified block of quadratic length the raw pair count stays fixed as the cutoff doubles. Normalization gives a nonnegative change while the period prediction is negative. We omit exact overlaps throughout.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} 11N36, 11N25.\par
\par
\noindent\textit{Short title.} Prime cutoffs in correlations.\par}
\section{A cutoff on primes}
Let $m\ge1$ be an integer. Fix nonempty finite sets $A,B\subset\mathbb Z$ of sizes $r,s$, respectively. Write $A_q,B_q$ for their images modulo a prime $q$ and $a_q,b_q$ for the sizes of these images. Assume $a_q,b_q<q$ whenever $q\nmid m$. Only primes not dividing $m$ are sieved. For ordinary admissible tuples one may take $m=1$. For forms $mn+a$ we take all offsets coprime to $m$ if the forms are intended to represent primes.

For $q\nmid m$ and an integral shift $h$, define
\begin{equation}\label{local}
 f_q(h)=\frac{1-|A_q\cup(B_q+mh)|/q}{(1-a_q/q)(1-b_q/q)},\qquad
 F_z(h)=\prod_{\substack{q\le z\\q\nmid m}}f_q(h).
\end{equation}
For $n$ uniform over a full sieve period, $F_z(h)$ is the joint survival probability for $mn+A$ and $m(n+h)+B$, divided by the product of their individual survival probabilities. This follows from the Chinese remainder theorem. Averaging the intersection size in \eqref{local} over $h\bmod q$ gives $a_qb_q/q$, so $f_q$ has mean one.

Let $\D=\{(a-b)/m:a\in A,b\in B\}$ be a set of distinct rational numbers. For $d\in\D$ let $w_d$ count its representations, and write $d=t_d/\ell_d$ in lowest terms with $\ell_d>0$. In particular $\ell_0=1$ if $0\in\D$. We study
\begin{equation}\label{moment}
 M_z(L)=\sum_{\substack{1\le h<L\\h\notin\D}}(L-h)F_z(h),\qquad
 \Delta(L,z)=M_\infty(L)-M_z(L).
\end{equation}
Here $L$ is a positive integer. We remove exact overlaps from both sums. For $h\notin\D$, a large prime at which the two reduced patterns intersect must divide one of the nonzero integers $\ell_dh-t_d$. The other large primes have local factor $1+O(q^{-2})$, so $F_\infty(h)$ exists. At a genuine overlap the product need not converge. For $A=B$ and no positive overlap, $2M_z$ is the second factorial moment of the number of surviving positions in $L$ consecutive slots divided by the square of the single-site survival probability. In the autocorrelation case with positive overlaps one must add the omitted finite-level pairs back to recover that moment.

For $A=B$, the omitted contribution to the normalized second factorial moment is exactly $2\sum_{1\le h<L,\ h\in\D}(L-h)F_z(h)$. It is a finite-cutoff term.

\paragraph{Related work.}
Gorodetsky~\cite{Gor} studies the variance of counts of integers without small prime factors. We compare two cutoff levels after removing exact overlaps between the two patterns. Aryan~\cite{Aryan} studies tuples of reduced residues. For $m=6$ and $A=B=\{-1,1\}$, the local product is recorded by Chen~\cite[eq.~(2)]{Chen} and its divisor expansion by Merdy~\cite[Lemma 2.1]{Merdy}. With the normalization of \cite[eq.~(1.1)]{Merdy}, the untruncated sum there is exactly $2M_\infty(L)/L-(L-1)$. General translated patterns with overlaps removed occur in~\cite{Patterns}. Farland~\cite{Farland} varies the internal gaps. We hold the patterns and step fixed and vary the largest included prime. In particular, a constant-term expansion with an $o(1)$ remainder for the untruncated normalized sum alone does not resolve the difference of order $1/\log L$ studied here. We use no asymptotic assertion from these preprints.

\subsection{The coefficients}
Since $\ell_d\mid m$, evaluation of $f_q(d)$ modulo $q\nmid m$ is well defined. Set
\begin{equation}\label{uv}
 U_q(d)=f_q(d),\qquad V_q(d)=\frac{q-U_q(d)}{q-1},\qquad
 C_d(k)=\prod_{\substack{q\nmid m\\q\mid k}}U_q(d)
          \prod_{\substack{q\nmid m\\q\nmid k}}V_q(d).
\end{equation}
The second factor $V_q(d)$ is the average of $f_q$ away from $d\bmod q$. Both local quantities are nonnegative. For all sufficiently large $q$ the intersection at $d$ has size $w_d$, giving
\begin{equation}\label{large}
 U_q(d)=1+w_d/q+O(q^{-2}),\qquad V_q(d)=1-w_d/q^2+O(q^{-3}).
\end{equation}
Thus the products converge, with zeros allowed. Put $J(x)=\log(1/x)-1+x$ on $0<x<1$ and $J(x)=0$ on $x\ge1$. Define
\begin{equation}\label{phi}
 \Phi(c)=-\frac{rs}{2c}+\sum_{d\in\D}\frac{w_d}{\ph(\ell_d)}
 \sum_{\substack{1\le k<\ell_d/c\\(k,\ell_d)=1}} C_d(k)J(kc/\ell_d),\qquad c>0.
\end{equation}
Here $\ph$ is Euler's totient, including $\ph(1)=1$. Constants throughout may depend on the fixed patterns and $m$.

\begin{theorem}[Fixed and moving cutoffs]\label{main}
Uniformly on compact subintervals of $0<c<\infty$,
\begin{equation}\label{fixed}
 \Delta(L,cL)=\frac{L}{\log L}\Phi(c)+O\big(L/(\log L)^2\big).
\end{equation}
More precisely, for any fixed $D,E,C>0$, uniformly for $(\log L)^{-D}\le c\le C$,
\begin{equation}\label{uniform}
 \Delta(L,cL)=L\left(\frac{\Phi(c)}{\log(cL)}-
 \int_c^\infty\frac{\Phi(x)\,dx}{x\log^2(Lx)}\right)
 +O_{D,E,C}\big(L/(\log L)^E\big).
\end{equation}
The constants in this last bound need not be effective.
\end{theorem}

\begin{corollary}[Which thresholds occur?]\label{jumps}
The function $\Phi$ is continuously differentiable. At $a>0$,
\begin{equation}\label{jump}
 \Phi''(a^-)-\Phi''(a^+)=\frac1{a^2}
 \sum_{\substack{d\in\D,\ k\ge1\\ \ell_d/k=a,\ (k,\ell_d)=1}}
 \frac{w_d C_d(k)}{\ph(\ell_d)}.
\end{equation}
A jump occurs exactly when some summand has no zero local factor. Only finitely many primes need to be tested for zeros.
\end{corollary}
\begin{proof}
On each compact subinterval the sum is finite. We have $J(1)=J'(1)=0$ and $J''(1^-)=1$. Apply \eqref{large} and nonnegativity in \eqref{uv}.
\end{proof}

\section{Averages along ordinary and prime shifts}
Write $\lambda=\log L$. Choose a fixed $Q$ exceeding $2(r+s)$, all prime factors of $m$, and all primes where the cardinalities of $A,B$ or the number of distinct elements of $\D$ drop on reduction. For $q>Q$ put
\[
 g_q=1-\frac{rs}{(q-r)(q-s)},\qquad
 e_q(h)=\frac{\sum_{d\in\D}w_d\ind_{q\mid \ell_d h-t_d}}{q-r-s}.
\]
Then $f_q(h)=g_q(1+e_q(h))$. Keep $F_Q$ intact, of fixed period $P=\prod_{q\le Q,\ q\nmid m}q$. This avoids division by a zero local factor. For squarefree $j$ supported on $Q<q\le z$ put $e_j^*(h)=\prod_{q\mid j} e_q(h)$, with the empty product equal to one. Thus
\begin{equation}\label{expand}
 F_z(h)=F_Q(h)\left(\prod_{Q<q\le z}g_q\right)\sum_j e_j^*(h).
\end{equation}

\begin{lemma}\label{averages}
Let $L\lambda^{-D}\le z\le CL$, with $C$ fixed and $D>0$. For each fixed $N>0$, uniformly for $0\le y\le L$,
\begin{equation}\label{ordinary}
 \sum_{\substack{1\le h\le y\\h\notin\D}} F_z(h)=y+O(L\lambda^{-N}).
\end{equation}
Fix $d=t/b\in\D$ in reduced form, $1\le k\le 2m\lambda^D$ and $(k,b)=1$. For $z\le y\le bL/k$, writing $h_p=(kp+t)/b$, we have
\begin{equation}\label{primes}
 \sum_{\substack{z<p\le y\\kp\equiv-t\pmod b}}F_z(h_p)
 =\frac{C_d(k)}{\ph(b)}\int_z^y\frac{du}{\log u}+O(L\lambda^{-N}).
\end{equation}
The letter $p$ always denotes a prime. The constants may depend on $C,D,N$.
\end{lemma}
\begin{proof}
Choose $Y=\lambda^T$ with $T$ sufficiently large in terms of $N,D$. In an interval $1\le h\le 2L$ excluding exact overlaps, the total contribution of $j>Y$ in \eqref{expand} is $O(LY^{-1/2}+L^{3/4})$. Indeed for $Y<j\le L$ the sum of $e_j^*$ is at most
\[
 (2L/j+1)K^{\omega(j)}/j
\]
for a fixed $K$, by counting at most $|\D|^{\omega(j)}$ classes. Sum using $\sum_j K^{\omega(j)}j^{-3/2}<\infty$. For $j>L$ use, pointwise,
\[
 \sum_{j>L}e_j^*(h)\le L^{-1/2}
 \prod_{\substack{q>Q\\q\mid\prod_{d\in\D}(\ell_dh-t_d)}}(1+K/\sqrt q)\ll L^{-1/4}.
\]
Indeed the integer in the divisibility condition is nonzero and $O(L^{|\D|})$ in absolute value, and sufficiently large factors are at most $q^{1/(4|\D|)}$. These bounds apply to any subset by positivity. In \eqref{primes} the map $p\mapsto h_p$ is injective and its values lie outside $\D$ for large $L$.

For $j\le Y$, $F_Qe_j^*$ is uniformly bounded and periodic modulo $Pj$. Completing periods in \eqref{ordinary} costs $O(Y^2)$ in total, including removal of finitely many shifts. The tail of the product of complete means is $O(Y^{-1/2})$ since the mean of $e_q$ is $O(q^{-2})$. Each full local factor has mean one, proving \eqref{ordinary}.

For \eqref{primes} the congruence specifies one reduced class modulo $b$, and $(b,Pj)=1$. Apply the Siegel--Walfisz theorem~\cite{Davenport} modulo $bPj$ at both endpoints for each reduced class. All moduli are $O(\lambda^T)$, endpoint logarithms are comparable to $\lambda$, and the total number of classes used is $O(Y^2)$. An error $O(L\lambda^{-N-2T-3})$ per class suffices. The resulting averages over the reduced classes modulo $Pj$ factor by the Chinese remainder theorem. Modulo $q\nmid m$, if $q\mid k$ then $h_p=d$ in the reduced-class average. Otherwise $h_p$ runs uniformly over the classes different from $d$. These alternatives give exactly \eqref{uv}.

To extend the averaged divisor sum uniformly in $k$, let $\overline e_q$ be the corresponding reduced-class mean. It is $O(1/q)$ for $q\mid k$ and $O(1/q^2)$ otherwise. The omitted mass is at most
\[
 Y^{-1/2}\prod_{Q<q\le z}(1+\sqrt q\,\overline e_q)
 \ll Y^{-1/2}\prod_{q\mid k}(1+K/\sqrt q)\ll Y^{-1/2} k.
\]
For $q>z$ we have $q\nmid k$, so extending the product of local means beyond $z$ costs $O(k/z)$ by \eqref{large}, also when a small factor vanishes. Taking $T>2(N+D+3)$ suffices. This proves the lemma.
\end{proof}

\subsection{Proof of Theorem~\ref{main}}
For $z=cL$ in the indicated range, $z^2>mL+\max_d|t_d|$ for large $L$. Thus for each retained $h$, at most $|\D|$ primes above $z$ divide any of the linear forms. Expanding only the factors above $z$ gives
\begin{align}\label{tail}
 F_\infty(h)-F_z(h)=F_z(h)\bigg(&-rs\sum_{p>z}p^{-2}
 +\sum_{d\in\D}w_d\sum_{\substack{p>z\\p\mid \ell_dh-t_d}}p^{-1}
 +O(z^{-2})\bigg).
\end{align}
Here $\sum_{p>z}p^{-2}\ll1/z$, and replacing $g_p$ by $1-rs/p^2$ costs $O(p^{-3})$ per prime. The formula holds also when $F_z(h)=0$. From \eqref{ordinary}, $M_z=L^2/2+O(L^2\lambda^{-N})$ by partial summation. Consequently the remainder in \eqref{tail} contributes $O(\lambda^{2D})$. The ordinary prime number theorem with logarithmic savings yields the generic contribution
\[
 -\frac{rsL^2}{2}\int_z^\infty\frac{du}{u^2\log u}+O(L\lambda^{-E}),
\]
using arbitrarily large $N$ and partial summation on the prime tail.

For each $d=t/b$ the exceptional relation is $bh-t=kp$. The left side cannot be a negative multiple of $p>z$ for large $L$. We need $k\le 2m\lambda^D$ and $(k,b)=1$. Conversely the congruence in \eqref{primes} recovers the shift. Replacing $(L-h_p)_+/p$ by $(L-kp/b)_+/p$ costs $O(1/p)$ per prime, including endpoints, where $v_+=\max(v,0)$. The total cost is polylogarithmic since $F_z(h)\ll(\log z)^{O(1)}$ by \eqref{expand} and Mertens' bound. For large $L$ the lower endpoint already excludes every exact overlap. Apply \eqref{primes} by partial summation. The new weight has supremum and total variation $O(\lambda^D)$ and there are $O(\lambda^D)$ choices of $k$, so $N>E+2D+3$ suffices. With $u=Lx$ this proves
\begin{equation}\label{integral}
 \Delta(L,cL)=L\int_c^\infty\frac{-\Phi'(x)}{\log(Lx)}\,dx+O(L\lambda^{-E}),
\end{equation}
since $-\frac{d}{dx}J(kx/b)=(1-kx/b)_+/x$. Integration by parts gives \eqref{uniform}. On compact $c$-ranges the integral in \eqref{uniform} is $O(\lambda^{-2})$ since $\Phi(x)=-rs/(2x)$ for $x\ge m$. This gives \eqref{fixed}. \hfill$\square$

\section{Accumulation of the jumps}
Let $R=\max_{d\in\D}w_d$ and $\eta=1/(2(R+1))$. In the autocorrelation case write
\begin{equation}\label{constant}
 H_{A,m}=\prod_{q\mid m}(1-1/q)^r
 \prod_{q\nmid m}\frac{(1-1/q)^r}{1-a_q/q}.
\end{equation}
This is positive. For $m=1$ it is the reciprocal of the ordinary singular series of $A$.

\begin{theorem}[Small cutoff ratios]\label{small}
There is an explicit real polynomial $\mathcal P$ of degree at most $R+1$ such that
\begin{equation}\label{smallphi}
 \Phi(c)=\mathcal P(\log(1/c))+O(c^\eta)\qquad(0<c\le1).
\end{equation}
Write $\omega(n)$ for the number of distinct prime divisors of $n$ and set
\begin{equation}\label{degree}
 j_d=\omega(\ell_d)+\#\{q\nmid m: U_q(d)=0\},\qquad
 e=\max_{d\in\D}(w_d+1-j_d).
\end{equation}
If $e<0$, then $\mathcal P=0$. Otherwise its degree is exactly $e$ and its leading coefficient is negative. Its residue formula is \eqref{polynomial} below. When $A=B$, its leading term is
\begin{equation}\label{leading}
 -\frac{rH_{A,m}}{2(r+1)!}\,X^{r+1}.
\end{equation}
In particular, for $A=B$ and any fixed $D>0$,
\begin{equation}\label{moving}
 \Delta\left(L,\frac L{(\log L)^D}\right)
 \sim -\frac{rH_{A,m}D^{r+1}}{2(r+1)!}
 \frac{L(\log\log L)^{r+1}}{\log L}.
\end{equation}
\end{theorem}

\begin{proof}
Fix $d=t/b$ and put $w=w_d$. For $\Re u>1$ the Dirichlet series of its weights factors as
\begin{align}
 Z_d(u)&=\sum_{(k,b)=1}\frac{C_d(k)}{k^u}
       =\zeta(u)\zeta(1+u)^w H_d(u),\label{series}\\
 H_d(u)&=\prod_{q\mid b}(1-q^{-u})\prod_{q\mid m}(1-q^{-1-u})^w\notag\\
 &\quad\times\prod_{q\nmid m}\left[(V_q(d)+(U_q(d)-V_q(d))q^{-u})(1-q^{-1-u})^w\right].\label{H}
\end{align}
Indeed, at $q\nmid m$ the local sum is $V_q+U_q q^{-u}/(1-q^{-u})$. This computation requires no division by $V_q$. At $q\mid m$ all exponents are allowed except when $q\mid b$, in which case only exponent zero is allowed. The factorization follows first for finite prime sets and then by absolute convergence. For example $C_d(k)\ll_\epsilon k^\epsilon$ follows from \eqref{large}.

For $\sigma=\Re u\ge-\eta$, the large-prime bracket in \eqref{H} is $1+O(q^{-2+2\eta})$ by cancellation of the terms $w q^{-1-u}$. The product is holomorphic on $\Re u>-1/2$ by the same argument on compact subsets, and bounded on the indicated strip. At $u=1$, $V_q+(U_q-V_q)/q=1$, hence
\begin{equation}\label{res1}
 \Res_{u=1} Z_d(u)=\ph(b)/b.
\end{equation}
At $u=0$, if $b>1$ at least one factor $1-q^{-u}$ vanishes.

The Mellin transform of $J$ on $\Re u>0$ is $1/(u^2(1+u))$ by direct integration. With $x=b/c$, Mellin inversion gives
\[
 \sum_{(k,b)=1} C_d(k)J(k/x)
 =\frac1{2\pi i}\int_{2-i\infty}^{2+i\infty}
 \frac{Z_d(u)x^u}{u^2(1+u)}\,du.
\]
Move the line to $\Re u=-\eta$. To justify this step, for $T=|\Im u|\ge 2$ and $-\eta\le\Re u\le 3$, Euler--Maclaurin summation of $\zeta(u)$ at $\lfloor T\rfloor$ gives
$|\zeta(u)|\ll T^{\max(1-\Re u,0)}\log(2T)$.
Indeed after the first derivative correction the remainder is $O((1+|u|)^2 T^{-1-\Re u})$ on this strip. Thus the integrand apart from $x^u$ is $O(T^{-2+(w+1)\eta}\log^{w+1}(2T))$. This is integrable and makes both horizontal integrals tend to zero for each $x$. The new vertical integral is $O(x^{-\eta})$.

The pole at one contributes $x\ph(b)/(2b)$. Multiplying by $w_d/\ph(\ell_d)$ and summing gives $rs/(2c)$ since $\sum w_d=rs$. This cancels the entire first term of \eqref{phi}. The residue at zero, possibly zero, contributes
\begin{equation}\label{polynomial}
 \mathcal P(X)=\sum_{d\in\D}\frac{w_d}{\ph(\ell_d)}
 \Res_{u=0}\frac{\zeta(u)\zeta(1+u)^{w_d}H_d(u)\ell_d^u e^{Xu}}{u^2(1+u)}.
\end{equation}
To see why the highest terms cannot cancel, consider the order of $H_d$ at zero. Each prime dividing $b$ contributes a simple zero with positive derivative from $1-q^{-u}$. For $q\nmid m$, the first factor in the bracket of \eqref{H} at zero is $U_q(d)$. If this is zero then that factor is $V_q(d)(1-q^{-u})$, again with positive derivative. All other factors are positive at zero, and the remaining infinite product converges absolutely to a positive number. Thus
\[
 H_d(u)=h_d u^{j_d}+O(u^{j_d+1}),\qquad h_d>0.
\]
For $n_d=w_d+1-j_d\ge0$ the contribution to \eqref{polynomial} has degree $n_d$ and leading coefficient $-w_d h_d/(2\ph(\ell_d)n_d!)$, by $\zeta(0)=-1/2$ and the unit residue of $\zeta$ at one. For $n_d<0$ there is no pole and no contribution. This proves the degree assertion.

If $A=B$ the only difference of multiplicity $r$ is zero, since no nonzero translation preserves a nonempty finite set. Here $U_q(0)=1/(1-a_q/q)$, so $H_0(0)=H_{A,m}$. Using $\zeta(0)=-1/2$ and $\Res_{u=0}\zeta(1+u)=1$ gives \eqref{leading}.

Finally take $c=(\log L)^{-D}$ in \eqref{uniform}. By \eqref{smallphi} and the tail for $x\ge m$, the integral there is $O((1+\log(1/c))^{r+2}/\log^2 L)$, which is of lower order than $|\Phi(c)|/\log(cL)$. This gives \eqref{moving}.
\end{proof}

\section{Examples and numerical checks}
\paragraph{Two twin pairs.}
Take $m=6$ and $A=B=\{-1,1\}$. The differences are $0,\pm1/3$ of multiplicities $2,1,1$. The terms with $d=0$ in \eqref{phi} give thresholds $1/k$, and the other two differences give $3/k$ for $3\nmid k$. Every coefficient is positive since $q\ge5$ and the union of two pairs has size at most four, with $f_q(d)<q$. Hence every $3/k$ occurs. The two nonzero differences have identical products by reflection and each has weight $1/\ph(3)=1/2$. The small-ratio formula reads
\[
 \Phi(c)=-\frac{H_{A,6}}{6}\log^3(1/c)+O(\log^2(1/c))\qquad(c\to0^+).
\]

\paragraph{An admissible triple.}
Let $m=1$, $A=B=\{0,2,6\}$. The positive overlaps $2,4,6$ are omitted. The only thresholds are $1/k$ with $k$ even. In fact every difference is even, so $U_2(d)=2$ and $V_2(d)=0$. For even $k$ divisible by three choose $d=0$, and for even $k$ not divisible by three choose $d=4$. Modulo three the surviving set is a singleton, so these choices give $U_3(0)>0$ and $V_3(4)>0$, respectively. Modulo five the surviving set consists of two adjacent classes, and both $0$ and $4$ are differences of those classes. Hence $U_5,V_5$ are positive for both choices. For $q\ge7$ the union has at most six elements and $f_q(d)<q$. This proves the assertion and illustrates why a single difference cannot decide every threshold.

\paragraph{A vanishing polynomial.}
For $m=210$, $A=\{1\}$, $B=\{-1\}$ the only difference is $1/105$. Now $j_d=3$ and $w_d=1$, hence $\Phi(c)=O(c^{1/4})$ as $c\to0^+$. There are still infinitely many jumps, at $105/k$ for $(k,105)=1$. Here $U_q=q/(q-1)$ and $V_q=q(q-2)/(q-1)^2$ for $q>7$. Thus the exceptional part of \eqref{phi} reduces to
\[
 \frac{1}{48}\prod_{q>7}\left(1-\frac{1}{(q-1)^2}\right)
 \sum_{\substack{k<105/c\\(k,105)=1}} J(kc/105)
 \prod_{\substack{q\mid k\\q>7}}\frac{q-1}{q-2}.
\]
At $c=1/1000$, \texttt{cancellation.py} gives approximately $499.99999856$ for this expression, compared with $-500$ for the generic term. With $P=4\cdot10^6$, the omitted logarithms after the prime-square correction have absolute sum at most $4\sum_{n>P}n^{-3}\le2/P^2$, since $|\log(1-(q-1)^{-2})+q^{-2}|\le4q^{-3}$ for $q>P$. This bounds only the analytic tail. The computation uses NumPy long doubles with a double-precision tail correction and does not certify rounding.

\paragraph{Finite products.}
The script \texttt{verify.py} computes $(M_{4L}-M_{cL})\log L/L$ from finite local products by multiplying along residue progressions. Table~\ref{table} uses $L=10^6$, $c=1/8$. The limit column is $\Phi(c)-\Phi(4)$, and the integral column uses the difference of the two main terms in \eqref{integral} with the same scaling. The mixed case uses $m=6$, $A=\{-1,1,5\}$ and $B=\{-1,1\}$. The singleton uses $m=1$, $A=B=\{0\}$.
\begin{table}[ht]
\centering
\begin{tabular}{lrrr}\hline
Patterns & Finite products & Limit & Integral\\\hline
Singleton & $-2.89392$ & $-2.68036$ & $-2.89689$\\
Twin pairs & $-4.85117$ & $-4.55649$ & $-4.85649$\\
Triple & $-24.99606$ & $-23.23742$ & $-25.07157$\\
Mixed & $-6.27596$ & $-5.91888$ & $-6.28213$\\\hline
\end{tabular}
\caption{Comparison at a fixed cutoff ratio. Values are rounded.}\label{table}
\end{table}

For a separate check on \eqref{leading}, take the $(r+1)$st forward difference of $\Phi(10^{-j})$ in $j$, divided by $(\log 10)^{r+1}$. Its limit is $-rH_{A,m}/2$. With the last index equal to six, the computed value and limit are $-0.50003$ and $-0.50000$ for the singleton, $-0.12621$ and $-0.12623$ for twins, and $-0.54849$ and $-0.52480$ for the triple. The triple shows a visible residual at these scales. Infinite products use primes through $4\cdot10^6$ with the leading $q^{-2}$ term of the logarithmic tail included via $\sum_p p^{-2}$. The numerical checks are illustrative and are not used in the proofs.

\section{Replacing the period by consecutive origins}\label{real}
The size of a window and the number of windows sampled are different parameters. Let $I_{A,z}(n)$ be the indicator that no prime $q\le z$, $q\nmid m$, divides any entry of $mn+A$. Write $\rho_A(z)=\prod_{q\le z,\ q\nmid m}(1-a_q/q)$ and similarly for $B$. For one origin define
\[
 Y_z(n)=\sum_{\substack{1\le i<j\le L\\ j-i\notin\D}}
 \frac{I_{A,z}(n+i) I_{B,z}(n+j)}{\rho_A(z)\rho_B(z)},\qquad
 \widehat M_z(t,H)=\frac1H\sum_{n=t+1}^{t+H} Y_z(n).
\]
Thus $H$ is the number of consecutive origins, possibly much smaller than the period. The average of either statistic over a full period is $M_z(L)$. Fix constants $0<\alpha<\beta$, write $u=\alpha L$, $v=\beta L$, $K=r+s$, and define the error of a measured change by
\begin{equation}\label{contrast}
 R_z(t,H)=\widehat M_z(t,H)-\widehat M_u(t,H)-\big(M_z(L)-M_u(L)\big).
\end{equation}
For $u\le z\le v$ the deterministic change subtracted here is, by Theorem~\ref{main},
\begin{equation}\label{prediction}
 \frac{L}{\log L}\big(\Phi(\alpha)-\Phi(z/L)\big)+O(L/\log^2 L).
\end{equation}
The sign in this formula matters for the example in Section~\ref{boundary}.

\begin{theorem}[Two forms of transfer]\label{sampling}
Let $L\to\infty$. The following bounds hold for the fixed patterns of Section~1.
\begin{enumerate}
\item For each $\epsilon>0$ and $E>0$, if
\begin{equation}\label{long}
 H\ge\exp\left((1+\epsilon)\frac{(\log L)^2}{\log\log L}\right),
\end{equation}
then $\sup_{t\in\mathbb Z}\sup_{u\le z\le v}|\widehat M_z(t,H)-M_z(L)|\ll_{\epsilon,E} L/(\log L)^E$.
\item For any positive integer $H$, choose $t$ uniformly modulo $P_v=\prod_{q\le v,\ q\nmid m}q$. Then
\begin{equation}\label{maximal}
 \E_t\sup_{u\le z\le v}|R_z(t,H)|^2\ll \frac{L^4(\log L)^{K^2-1}}{H}.
\end{equation}
Consequently, if $H/(L^2(\log L)^{K^2+1})\to\infty$, the error is $o(L/\log L)$ in probability, simultaneously for all cutoffs in the band.
\end{enumerate}
The bounds are sufficient conditions. The probability in part 2 is over residue classes of starting points, with no assertion that the same proportion holds in a prescribed short range of starts.
\end{theorem}
Uniform sampling modulo the full period does not describe the distribution conditional on a prescribed block. The quadratic block below therefore measures a failure of uniform prediction without establishing an optimal threshold.

\subsection{Arbitrary origins}
Fix a summand $(i,j)$. At a prime $q\nmid m$ let $\nu_q\le K$ be the number of classes of $n$ it forbids. For squarefree $d$ composed of the sieving primes put $\nu(d)=\prod_{q\mid d}\nu_q$. The number of integers in the interval hitting every forbidden set for $q\mid d$ is $H\nu(d)/d+O(\nu(d))$, uniformly in $t$. For $J\ge1$, Bonferroni's two successive truncations of orders $J-1,J$ bound the difference of the empirical survival fraction and its complete-period probability in absolute value by
\begin{equation}\label{bonf}
 \frac{(\sum_{q\le z,\ q\nmid m}\nu_q/q)^J}{J!}
 +\frac1H\sum_{j'=0}^J\frac{(K\pi(z))^{j'}}{j'!}.
\end{equation}
Indeed the first term bounds the gap between the two complete-period truncations and the second bounds all the counting errors. Here $\pi(z)$ is the prime counting function. Choose $J=\lceil(1+\epsilon/2)\log L/\log\log L\rceil$. The prime reciprocal sum is $O(\log\log L)$, so Stirling's formula bounds the first term by $L^{-1-\epsilon/2+o(1)}$. The logarithm of the numerator of the second term is at most $(1+\epsilon/2+o(1))(\log L)^2/\log\log L$. By \eqref{long} this term is smaller than any fixed inverse power of $L$. Multiply by $1/(\rho_A\rho_B)\ll(\log L)^K$ and sum over fewer than $L^2$ pairs. This proves part 1.

\subsection{A maximal bound for the change}
For the same pair, retain the forbidden sets $S_q$ of sizes $\nu_q$. If some $\nu_q=q$ for $q\le u$, its summand is zero throughout the band. Otherwise no such obstruction occurs up to $v$ for large $L$. Define
\[
 W_z(n)=\prod_{q\le z,\ q\nmid m}
 \frac{\ind_{n\bmod q\notin S_q}}{1-\nu_q/q},\qquad
 T_z(t)=H^{-1}\sum_{l=1}^H W_z(t+l).
\]
The pair contribution to $\widehat M_z$ is $F_z(j-i)T_z(t)$. Under the uniform choice of $t$, successive residues modulo the sieving primes are independent. Each new local multiplier has conditional mean one, for each $l$ separately. Hence $T_z$ is a martingale in the primes revealed up to $z$.

For clarity, write $e(x)=\exp(2\pi\mathrm i x)$ in this subsection. The normalized local multiplier has constant Fourier coefficient one, and all its nonconstant coefficients have absolute value at most $\nu_q/(q-\nu_q)$ by summing over the forbidden classes. By the Chinese remainder theorem the coefficient of a reduced frequency $a/d$ in $W_v$, $d\mid P_v$, is at most $\prod_{q\mid d}\nu_q/(q-\nu_q)$ in absolute value. Coefficients with $d\mid P_u$ are unchanged from $W_u$. For $d>1$, orthogonality gives
\begin{equation}\label{fejer}
 \sum_{a=1}^{d-1}\left|\frac1H\sum_{l=1}^H e(al/d)\right|^2
 =\frac{b(d-b)}{H^2}\le\frac dH,\qquad b=H\bmod d.
\end{equation}
Indeed only the final $b$ terms remain at nonzero frequencies. Put $a(q)=q(\nu_q/(q-\nu_q))^2$. Parseval and \eqref{fejer} imply
\begin{align*}
 \E|T_u-1|^2&\le H^{-1}\prod_{q\mid P_u}(1+a(q))\ll H^{-1}(\log L)^{K^2},\\
 \E|T_v-T_u|^2&\le H^{-1}\prod_{q\mid P_u}(1+a(q))
 \left(\prod_{u<q\le v}(1+a(q))-1\right)
 \ll H^{-1}(\log L)^{K^2-1}.
\end{align*}
For large $q$, $a(q)\le K^2/q+O_K(q^{-2})$, and $\sum_{u<q\le v}1/q\ll1/\log L$. The second product restriction is essential here. Doob's $L^2$ maximal inequality bounds $\E\sup_{u\le z\le v}|T_z-T_u|^2$ by four times the last second moment. In this finite setting the inequality follows by stopping at first passage above a level $y$, which gives $y\Pr(S>y)\le\E[|T_v-T_u|\ind_{S>y}]$ for $S=\sup_z|T_z-T_u|$ in the band. Integration in $y$ and Cauchy--Schwarz finish the argument.

For $h=j-i\notin\D$, the large-prime expansion used in \eqref{tail} gives $F_z(h)=F_u(h)(1+O(1/L))$ uniformly in the band. Each pair therefore contributes to \eqref{contrast} the expression
\[
 F_z(h)(T_z-T_u)+(F_z(h)-F_u(h))(T_u-1).
\]
The $L^2$ norm of its supremum in absolute value is $\ll F_u(h)(\log L)^{(K^2-1)/2}/\sqrt H$. Sum the norms by the triangle inequality and use $M_u(L)\ll L^2$ from Lemma~\ref{averages}. Squaring gives \eqref{maximal}. Chebyshev's inequality gives the final assertion. \hfill$\square$

\section{What transfers to twin-prime candidates?}\label{boundary}
Throughout this section $m=6$, $A=B=\{-1,1\}$, $\rho=\rho_A$ and $G=H_{A,6}$ as in \eqref{constant}. Here $G$ always denotes the product in \eqref{constant}, irrespective of conventions for twin-prime constants elsewhere. Write $X_z(n)=\sum_{i=1}^L I_{A,z}(n+i)$. Since no positive integer is a difference in $\D$,
\[
 Y_z(n)=\binom{X_z(n)}2/\rho(z)^2.
\]
We distinguish the number of surviving centres from the number of unordered pairs of distinct centres.

\begin{corollary}[Typical windows in long blocks]\label{most}
Assume \eqref{long}. For each fixed $D>0$, uniformly in the block origin $t$, all but $O_D(H/(\log L)^D)$ origins $t<n\le t+H$ satisfy
\[
 X_z(n)=(1+O_D((\log L)^{-D}))L\rho(z)
 \quad\text{simultaneously for }\alpha L\le z\le\beta L.
\]
In particular these windows contain $\gg L/(\log L)^2$ survivors.
\end{corollary}
\begin{proof}
For fixed $z$ the normalized block mean of $X_z$ is $L+O_E((\log L)^{-E})$ after dividing by $\rho(z)$, by \eqref{bonf} for one position. Theorem~\ref{sampling} controls the second factorial moment. We record a quantitative bound for the period average. For $1\le h<L$, expand \eqref{expand} and repeat the proof of Lemma~\ref{averages} with $Y=L^{1/4}$. The errors for a prefix of shifts are $O(Y^2+LY^{-1/2}+L^{3/4})=O(L^{7/8})$. Hence $2M_z=L^2+O(L^{15/8})$. Using $1/\rho(z)\ll\log^2 L$ gives
\[
 \frac1H\sum_{n=t+1}^{t+H}\left(\frac{X_z(n)}{L\rho(z)}-1\right)^2\ll L^{-1/8}.
\]
Take a grid on $[\alpha L,\beta L]$ including both endpoints with spacing at most $L/(\log L)^{D+1}$ and $O((\log L)^{D+1})$ points. Across adjacent points the relative change in $\rho$ is $O((\log L)^{-D-1})$, even if every intervening integer is counted as a prime. Chebyshev's inequality, a union bound and monotonicity of $X_z$ and $\rho(z)$ give the claim.
\end{proof}

\paragraph{A classical all-interval bound at a lower cutoff.}
For comparison, let $S(t,H;z)=\sum_{t<n\le t+H} I_{A,z}(n)$. The dimension-two lower and upper bound sieves of Diamond, Halberstam and Richert~\cite{DHR,Franze} give, uniformly in $t$,
\begin{equation}\label{dhr}
 S(t,H;H^{1/4.27})\asymp H/(\log H)^2.
\end{equation}
Indeed each squarefree $d$ coprime to six forbids, in the sense $d\mid(6n-1)(6n+1)$, precisely $2^{\omega(d)}$ classes. The main density is $2^{\omega(d)}/d$ with counting error at most $2^{\omega(d)}$. The dimension condition follows from the Mertens product with the two small primes removed. At level $H^{1-\delta}$ the sum of the absolute errors, even with a fixed weight $C^{\omega(d)}$, is $O_C(H^{1-\delta}(\log H)^{O_C(1)})$ by the divisor bound on average. Choose $\delta>0$ so small that $4.27(1-\delta)$ exceeds the dimension-two lower sifting limit $\beta_2\simeq4.266$. This gives \eqref{dhr}, including the upper bound. Endpoint conventions can be absorbed by an arbitrarily small change in the sieve parameter within this strict margin. This is an application of a classical bound. In particular $X_z(n)\ll L/\log^2 L$ for $z\ge L^{1/4.27}$ by monotonicity. The lower bound does not persist by the same argument when $z$ increases.

\subsection{A sign obstruction in a specified block}
Let $\mathcal I_L=[L^2,\lfloor4L^2/3\rfloor]\cap\mathbb Z$ and $H_L=|\mathcal I_L|$. Use $\langle\cdot\rangle$ for averaging over $n\in\mathcal I_L$. Define $T(n)$ to count $1\le i\le L$ for which $6(n+i)\pm1$ are both prime.

\begin{theorem}[Failure at the square-root scale]\label{sign}
For sufficiently large $L$ and every $n\in\mathcal I_L$,
\begin{align}
 Y_{6L}(n)-Y_{3L}(n)&=\left(\rho(6L)^{-2}-\rho(3L)^{-2}\right)\binom{T(n)}2\ge0,\label{actual}\\
 M_{6L}(L)-M_{3L}(L)&=-\frac{L}{3\log L}+O(L/\log^2 L).\label{negative}
\end{align}
Thus even averaging over this entire block of $H_L\sim L^2/3$ origins cannot reproduce the period change up to $o(L/\log L)$. The same sign obstruction applies to every subinterval of the block.
\end{theorem}
\begin{proof}
All tested integers lie strictly between $6L$ and $9L^2$. A composite has a prime factor at most $3L$, which cannot be two or three. A prime in this range survives both cutoffs. Hence $X_{3L}=X_{6L}=T$ throughout the block, proving \eqref{actual}. For $1\le h<L$ no prime $p>3L$ divides $h(3h-1)(3h+1)$. Consequently
\[
 M_{6L}=M_{3L}\prod_{3L<p\le6L}\left(1-\frac4{(p-2)^2}\right).
\]
The product is less than one for large $L$. Formula \eqref{negative} follows from \eqref{prediction} since $\Phi(c)=-2/c$ for $c\ge3$. Equivalently one may apply the prime number theorem directly to this product. Any observed increase comes entirely from the normalization. With the raw count of pairs the measured change is zero.
\end{proof}

\subsection{What a positive lower bound would require}
The sign alone gives no twin-prime lower bound. To quantify the missing estimate, set
\[
 D_L=\frac{\log L}{L^2}\langle Y_{6L}-Y_{3L}\rangle,\qquad
 Z_L(n)=\frac{\log^2 L}{L}T(n),\qquad \mu_L=\langle Z_L\rangle.
\]
\begin{corollary}\label{equiv}
Writing $\gamma$ for Euler's constant, we have
\begin{equation}\label{second}
 D_L=2e^{4\gamma}G^2\log 2\ \big(\mu_L^2+\langle (Z_L-\mu_L)^2\rangle\big)+o(1).
\end{equation}
In particular $\liminf_{L\to\infty}D_L>0$ is equivalent to having $\gg L^2/\log^2 L$ twin centres in $\mathcal I_L$ for all sufficiently large $L$.
\end{corollary}
\begin{proof}
By Mertens' theorem $\rho(3L)\sim e^{-2\gamma}/(G\log^2 L)$. The prime number theorem and partial summation give
\[
 \log\frac{\rho(3L)^2}{\rho(6L)^2}=4\sum_{3L<p\le6L}\frac1p+O(1/L)
 \sim \frac{4\log 2}{\log L}.
\]
Thus the prefactor in \eqref{actual} is asymptotic to $4e^{4\gamma}G^2(\log 2)\log^3 L$. By \eqref{dhr}, $0\le Z_L\ll1$. Substituting $2\binom{T}2=T^2-T$ yields \eqref{second}, the linear term being $O(\log^2 L/L)$. Since $\mu_L^2\le\langle Z_L^2\rangle\ll\mu_L$, a positive lower limit is equivalent to $\liminf\mu_L>0$. Each interior centre is counted exactly $L$ times in the sliding sum. At the boundaries the total error is $O(L^2)$, giving
\[
 \mu_L=\frac{\log^2 L}{H_L}\#\{j\in\mathcal I_L:6j-1,6j+1\text{ both prime}\}+O(\log^2 L/L).
\]
This proves the equivalence without establishing either lower bound.
\end{proof}

\paragraph{A conditional benchmark.}
If $Z_L$ converges in mean square over these blocks to $1/(4G)$, then \eqref{second} gives $D_L\to e^{4\gamma}\log(2)/8\simeq0.87189$. The value $1/(4G)$ uses the singular-series density $1/G$ and $\log(6L^2)\sim2\log L$. Mean-square convergence here is a separate unproved hypothesis, stronger than a prediction of the global count alone.

\paragraph{Finite checks.}
The program \texttt{interval\_checks.py} sieves both cutoffs separately and verifies their entire survival arrays against an independent segmented prime sieve. The middle columns below are changes in the same normalized pair statistic, with no rescaling. The last column uses the rescaling defining $D_L$.
\begin{center}
\begin{tabular}{rrrrr}\hline
$L$ & Origins & Period change & Block change & $D_L$\\\hline
64 & 1,366 & $-3.52$ & $824.77$ & 0.83743\\
256 & 21,846 & $-11.76$ & $10,334.23$ & 0.87441\\
1,024 & 349,526 & $-40.18$ & $136,827.89$ & 0.90448\\
4,096 & 5,592,406 & $-140.33$ & $1,834,142.34$ & 0.90933\\\hline
\end{tabular}
\end{center}
For $L=4$ the program also enumerates all $85,085$ origins modulo $5\cdot7\cdot11\cdot13\cdot17$ and checks the conditional averages in the martingale argument for four lengths $H$. The finite upper bounds in this test are loose. Neither numerical experiment proves a limiting assertion.

\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data availability.} The mathematical arguments are given in the text. Supporting computational material is supplied separately.


\begin{thebibliography}{99}
\bibitem{Aryan} F. Aryan, The distribution of $k$-tuples of reduced residues, \emph{Mathematika} 61 (2015), 72--88. DOI 10.1112/S0025579314000151.
\bibitem{Chen} R. Chen, Twin counts in short intervals: singular-series rigidity and the density-gradient variance, preprint (2026). DOI 10.5281/zenodo.20597725.
\bibitem{Davenport} H. Davenport, \emph{Multiplicative Number Theory}, third edition, revised by H. L. Montgomery, Springer, 2000.
\bibitem{DHR} H. G. Diamond and H. Halberstam, \emph{A Higher-Dimensional Sieve Method}, with an appendix by W. F. Galway, Cambridge Tracts in Mathematics 177, Cambridge University Press, 2008.
\bibitem{Farland} J. S. Farland, Second-order asymptotics for sums of singular series over translates of a prime pair: every even gap, moving windows, and two different gaps, preprint v1.3 (2026). DOI 10.5281/zenodo.24962315.
\bibitem{Franze} C. S. Franze, Sifting limits for the $\Lambda^2\Lambda^-$ sieve, arXiv:1012.3809, p.~2 (2010).
\bibitem{Gor} O. Gorodetsky, The variance of integers without small prime factors in short intervals, \emph{Math. Z.} 308 (2024), doi:10.1007/s00209-024-03601-w.
\bibitem{Patterns} K. L. Merdy, A root-summed Fourier proof of weighted singular-series asymptotics for translated prime patterns, preprint (2026). DOI 10.5281/zenodo.24649562.
\bibitem{Merdy} K. L. Merdy, Second-order asymptotics for the weighted singular series of translated twin prime pairs, preprint (2026). DOI 10.5281/zenodo.24741964.
\end{thebibliography}
\end{document}